\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.7cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fourier flattening of uniformly perfect measures on finite-type curves},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={uniformly perfect measures, Fourier flattening, finite-type curves, affine non-concentration}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Fourier flattening on finite-type curves]{Fourier flattening of uniformly perfect measures on finite-type curves}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 28A80; Secondary 42A38, 42B10}
\keywords{Uniformly perfect measures, Fourier flattening, finite-type curves, affine non-concentration.}
\newcommand{\R}{\mathbb R}

\newcommand{\dist}{\operatorname{dist}}

\begin{document}
\begin{abstract}
We prove Fourier flattening for uniformly perfect image and parameter probabilities on finite-type curves in every dimension, including stationary points and self-intersections. Positive arc extensions and transverse convolution grouping yield high local Fourier moments, and for smooth curves with finite first motion order everywhere we characterize universal image-measure flattening by finite-type spanning.
\end{abstract}
\maketitle

\section{Introduction}
For a Borel probability $\sigma$ on $\R^d$, use
$\widehat\sigma(\xi)=\int e^{-2\pi i x\cdot\xi}d\sigma(x)$.
We say that $\sigma$ is Fourier flattening if for every
$\epsilon>0$ there is $p\ge1$ such that
\[
                      \int_{B_R}|\widehat\sigma|^p
                                       \le C_{\sigma,\epsilon}R^\epsilon
                                      \quad (R\ge1).
\]
Algom and Orponen~\cite[Theorem 1.2]{AO}
proved this property for uniformly perfect
probabilities supported on strictly convex
planar $C^2$ graphs. Their discussion on p.~4
raises the extension to more general curves and
higher dimensions; the setting includes, but
is not limited to, the two nondegenerate
curve classes for self-similar parameters
treated earlier by Algom and Khalil~\cite{AK}.
We work with finite-order spanning of the
derivatives and arbitrary uniformly perfect
probabilities, rather than assuming a
self-similar description. Our external input
is the affine-non-concentration flattening
theorem of Khalil~\cite[Corollary 11.4 and
Remark 11.5]{K}. The original curve itself
generally does not satisfy affine
non-concentration at its tangent
hyperplane, so it is not legitimate
to apply that theorem directly.

\subsection{Beyond planar convex graphs and self-similarity}
Algom and Orponen's Theorem~1.2 already covers the planar strictly convex \(C^2\) graph case; their Section~1.1 (v2) points toward general curves and higher dimensions. The self-similar nondegenerate curve result of Algom and Khalil \cite{AK} allows higher-dimensional ambient space but requires a self-similar parameter measure. Neither prior scope includes arbitrary uniformly perfect image measures on finite-type curves, or arbitrary uniformly perfect parameters at stationary points and self-intersections. Here finite derivative spanning gives the transverse grouping even at such singularities. The converse in Theorem~\ref{thm:converse} characterizes universal image-measure flattening under the specific smooth-curve assumption of a finite first nonzero derivative at every point. It does not give a converse for all smooth curves or individual measures. The ambient non-concentration theorem of Khalil is used as a stated external input; the construction of positive arc extensions and grouped convolutions is supplied here.

Recall that a compactly supported Borel
probability is uniformly perfect in the
sense of~\cite[Definition 1.1]{AO}
if for $D_0>1$, $0<\beta<1$,
\begin{equation}\label{eq:UP}
 \sigma(B(x,r))\le\beta\sigma(B(x,D_0 r))
   \quad\text{whenever}\quad
             \operatorname{supp}\sigma\not\subset B(x,D_0r).
\end{equation}
Assume its support diameter is at least
$d_*>0$. This quantitative condition
excludes a single atom.

\begin{theorem}\label{thm:main}
Let $d\ge2$ and $k\ge d$.
Let $K$ be the union of the images of
finitely many compact interval curves
$\gamma\in C^k$ satisfying at each point
\begin{equation}\label{eq:finite}
              \operatorname{span}\{\gamma'(t),\ldots,
                                 \gamma^{(k)}(t)\}=\R^d .
\end{equation}
At interval endpoints derivatives are
one-sided. If $\sigma$ is a uniformly
perfect probability supported on $K$
with parameters as above, then for
every $\epsilon>0$ there exists a positive
even integer $p=p(d,k,D_0,\beta,\epsilon)$
such that
\[
                 \int_{|\xi|\le R}|\widehat\sigma(\xi)|^p d\xi
                       \le C_{\gamma,d_*,D_0,\beta,\epsilon}R^\epsilon.
\]
The constant may depend on the entire
finite curve family. If instead $\mu$
is a uniformly perfect probability on
a parameter interval with support
diameter bounded below, then its
pushforward by any such $\gamma$
has the same conclusion. Both versions
allow stationary points and
self-intersections.
\end{theorem}
For $d=1$ the image-measure conclusion
is directly included in the ambient
affine-non-concentration theorem since
hyperplanes in a line are points.
The finite-type condition contains
the usual class whose first $d$
derivatives span everywhere.
\begin{corollary}
A real-analytic curve defined on
a connected open neighborhood of
a compact parameter interval, whose
image is not contained in an affine
hyperplane, also satisfies~\eqref{eq:finite}
for some finite common $k$ and hence has both flattening conclusions of Theorem~\ref{thm:main}.
\end{corollary}\begin{proof}
Indeed, failure
of all positive-order derivatives
to span at one point would give
a normal scalar analytic function
constant near that point, hence
constant throughout the connected neighborhood by analytic continuation. Compactness selects a finite common highest order.
\end{proof}
Section 5 proves the converse for
smooth curves when the first moving
derivative has finite order everywhere.

\section{Positive domination and grouped convolutions}
We first state and prove the precise
grouping principle used to reduce
curve measures to the ambient
non-concentration theorem.
Take a fixed nonnegative smooth compact
weight $\Phi$ on $\R^d$ such that
$\Phi\ge1$ on the unit ball and its
inverse Fourier transform is
nonnegative, and $\Phi$ is supported
in a fixed ball $B_C$.
For example use a sufficiently large
nonnegative smooth frequency bump
convolved with its reflection,
then normalize its value on $B_1$.
Define
\[
 N_R(\lambda)^2=\int\Phi(\xi/R)
                               |\widehat\lambda(\xi)|^2d\xi .
\]
The square root is a seminorm and
satisfies the triangle inequality.
For finite positive measures,
\begin{equation}\label{eq:dom}
 0\le\lambda\le\nu\ \Longrightarrow\ N_R(\lambda)\le N_R(\nu),
    \qquad N_R(\lambda*\rho)\le\|\rho\|N_R(\lambda).
\end{equation}
Indeed expand the square by Fubini
as $R^d\iint\check\Phi(R(x-y))
d\lambda(x)d\lambda(y)$ using the
nonnegative inverse kernel. The
second inequality is the Fourier
product and the bound
$|\widehat\rho|\le\|\rho\|$.
Thus this comparison is valid in
the special weighted local integral,
not as a pointwise inequality of
Fourier transforms.

\begin{proposition}[Grouped convolution principle]\label{prop:grouping}
Suppose $\lambda$ is a positive
measure of mass at most one, and
that for each sufficiently small
$0<u<1$ one can write
\begin{equation}\label{eq:groupinput}
 \begin{gathered}
 \lambda^{*b}=G_u+E_u,\qquad \|E_u\|\le C u^a,\\
 G_u\le\sum_i c_i(\mathcal A_i)_*\nu_i,
      \quad \sum_i c_i\le C u^{-B},\\
 \mathcal A_i(x)=v_i+A_i x,\quad
             \|A_i\|\le C,\quad |\det A_i|\ge c u^D ,
 \end{gathered}
\end{equation}
with all coefficients and measures
nonnegative, $b$ a fixed positive
integer, $a>0$, $B,D\ge0$.
Assume the probabilities $\nu_i$
have, uniformly in $u,i$,
for each $\eta>0$ an integer
$h=h(\eta)$ with
\begin{equation}\label{eq:uniform}
             \int_{B_R}|\widehat\nu_i|^{2h}
                                       \le C_\eta R^\eta .
\end{equation}
Then for $0<\epsilon<1$ one
may choose
\[
 h=h(\epsilon/2),\quad
 \kappa=\frac{\epsilon}{2(1+2Bh+D)},\quad
 M=h+\left\lceil\frac{d}{2a\kappa}\right\rceil,
                                     \qquad p=2bM
\]
to obtain $\int_{B_R}|\widehat\lambda|^p
\lesssim_\epsilon R^\epsilon$.
\end{proposition}
\begin{proof}
Take $u=R^{-\kappa}$ for sufficiently large $R$; on the bounded initial range, $|\widehat\lambda|\le1$ bounds the integral by $|B_R|$.
Expand $M$ convolution copies
of $G_u+E_u$. The part with at least
$h$ good copies is dominated by
$\binom Mh G_u^{*h}*(\lambda^{*b})^{*(M-h)}$,
because we may specify just
those $h$ good copies and restore
the others to full measures.
The other part has mass
$O_M(u^{a(M-h+1)})$ and hence
$N_R$ norm at most
$C_M R^{d/2}u^{a(M-h+1)}=O(1)$
by the chosen $M$.
For any $h$ probabilities in
the domination sum, Hölder
with exponent $h$ for their
squared Fourier factors gives
\[
 \begin{split}
 N_R(*_{j=1}^{h}(\mathcal A_j)_*\nu_j)^2
 &\lesssim\prod_{j=1}^h
 \left(\int_{B_{CR}}|\widehat\nu_j(A_j^{\mathsf T}\xi)|^{2h}
                                      d\xi\right)^{1/h}\\
 &\lesssim u^{-D}R^{\epsilon/2}.
 \end{split}
\]
The change of variables has
Jacobian bounded by $u^{-D}$
and the bounded linear norm
puts the image inside a fixed
multiple of $B_R$; translations
do not change magnitudes.
Use~\eqref{eq:dom} and sum the
products of the $h$ coefficients
in the norm before squaring.
The resulting bound is
\[
 N_R(\lambda^{*bM})^2\lesssim
                        1+u^{-2Bh-D}R^{\epsilon/2}\lesssim R^\epsilon.
\]
Since $\Phi\ge1$ on $B_1$,
the left dominates the desired
$p$th Fourier moment. This
argument first fixes the
number $h$ of good groups,
then permits more independent
groups $M$ to suppress the
bad mass; only the fixed
number of good groups incurs
the partition loss.
\end{proof}

The uniform input~\eqref{eq:uniform}
will follow from Khalil's result
in the following exact form.
For compactly supported probabilities
on $\R^d$ with common support
diameter bound, suppose for a
common $c\ge1$, modulus
$\varphi(t)\to0$, and $0<r\le r_0$
that
\begin{equation}\label{eq:ANC}
 \nu(B(z,r)\cap W(tr))\le\varphi(t)\nu(B(z,cr)),
 \quad z\in\operatorname{supp}\nu,\quad 0<t<1
\end{equation}
for every affine hyperplane $W$
($W(w)$ denotes its width-$w$
distance neighborhood).
Then~\cite[Corollary 11.4,
Remark 11.5]{K} supplies a
uniform exceptional set estimate:
for each $\eta>0$ there is $\tau=\tau(\eta)>0$, uniform over the family, depending on dimension, loss and the shared non-concentration parameters, such that
the set in $B_R$ where
$|\widehat\nu|\ge R^{-\tau}$
is covered by $O(R^\eta)$
unit balls. On its complement
the moment is bounded by
$C R^{d-2h\tau}$ and on it
by $C R^\eta$, since
$|\widehat\nu|\le1$.
Choose $h(\eta)=\max(1,\lceil d/(2\tau(\eta))\rceil)$ to obtain~\eqref{eq:uniform}.
For $r_0<1$ translate the support and dilate space by $1/r_0$; this makes the cutoff one and multiplies the fixed support diameter bound by $1/r_0$. In Definition 11.1 of~\cite{K}, one can take the exceptional point set empty and all sufficiently fine scales good, with the shared modulus and enlarged radius from~\eqref{eq:ANC}. Omitting any bounded number of initial scales is harmless in the asymptotic good-scale fraction. Remark 11.5(2) permits fixed nested balls containing the entire dilated support, rather than requiring diameter one. The diameter enters the covering constant in Corollary 11.4, not its threshold exponent. Changing frequency back costs a fixed Jacobian and radius factor: with $\widetilde\nu=(x/r_0)_*\nu$,
$\int_{B_R}|\widehat\nu|^{2h}=r_0^{-d}\int_{B_{r_0R}}|\widehat{\widetilde\nu}|^{2h}$, up to the harmless translation phase. When $r_0R<1$ the integral of the original measure is bounded by the ball volume on this fixed initial range. Crucially
Remark 11.5 permits the larger
ball on the right-hand side
of~\eqref{eq:ANC}; we do not
replace it by the original
ball on the unsupported
assumption of doubling.

\section{A positive extension of projections off an arc}
From~\eqref{eq:UP}, put
$\delta=\log(1/\beta)/\log D_0>0$
and $r_0=\min(1,d_*/4)$.
Iterating with
$\lfloor\log_{D_0}(r/s)\rfloor$
admissible steps gives
\begin{equation}\label{eq:power}
 \sigma(B(x,s))\le\beta^{-1}(s/r)^\delta
                               \sigma(B(x,r)),
                                      \quad0<s\le r\le r_0 .
\end{equation}
All larger balls in this iteration
have radius at most $r_0$, hence
cannot contain the entire support:
their diameter is less than
$d_*$ by choice of cutoff.
For centers restricted to
support points this derivation
also works. For small balls
with arbitrary centers that
have nonzero mass, recenter
at a support point and enlarge
radius by a factor two, so a
uniform ball-mass bound of
power $\delta$ follows
from~\eqref{eq:power}.

Let $A$ be a nonempty compact
set (in applications a curve
subarc), and $\pi$ a unit
linear functional satisfying
$|y-z|\le2|\pi y-\pi z|$ on $A$.
With independent $Y\sim\sigma$
and $U$ uniform on $[-1,1]$,
define a real-line probability
\[
                  \nu=\mathcal L(\pi Y+\dist(Y,A)U).
\]
For every $0\le\lambda\le\sigma|_A$,
its projection $\pi_*\lambda\le\nu$
because no displacement occurs
on $A$. We claim that
\begin{equation}\label{eq:E2}
 \nu(B(b,tr))\le C t^\alpha\nu(B(b,25r)),
   \quad0<t<1,\quad0<r\le r_0,\qquad
                       \alpha=\tfrac12\min(1,\delta).
\end{equation}
This statement concerns the full
probability $\nu$, not the
normalized restriction to an
arc. The latter need not keep
the reverse doubling condition,
which is why this extension
is required.

Set $s=\sqrt t\,r$. Consider
first input points $y$ with
$\dist(y,A)\le s$ that can
contribute to the output
interval $B(b,tr)$. Take
a nearest arc point $z$; then
$|\pi z-b|\le tr+2s\le3s$.
By the inverse Lipschitz
condition, all such $z$ have
diameter at most $12s$, and
all contributing $y$ have
diameter at most $14s$.
If the part has positive
mass, choose one such support
point $y_0$ (or a closure
point, with the same
non-strict bounds).
All its input mass is
contained in $B(y_0,16s)$.
When $16s\le r$, apply
\eqref{eq:power} to bound the
mass by $C t^{\delta/2}
\sigma(B(y_0,r))$.
Every point $y$ of this larger
ball has $|\pi y-b|\le r+2s$
and $\dist(y,A)\le r+s$;
all its outputs therefore satisfy
\[
 |\pi y+\dist(y,A)U-b|\le 2r+3s\le (2+3/16)r<25r.
\]
Here the bound on $|\pi y_0-b|$ follows from the existence of an output in $B(b,tr)$, which implies $|\pi y_0-b|\le tr+s\le2s$.
So the desired bound holds
for the small-distance
portion. When $16s>r$,
$t>16^{-2}$ and the whole
small output interval is
already contained in the
large output interval,
making~\eqref{eq:E2} true
with a larger fixed constant.

For $l=\dist(y,A)>s$,
the conditional output is
uniform on an interval of
length $2l$. When it meets
$B(b,tr)$ its intersection
with $B(b,25r)$ has length
at least $\min(l,r)$:
from an intersection point
move along the output
interval toward its center,
and use the large radius.
Its intersection with the
tested small interval has
length at most $2tr$.
Their ratio is bounded by
$2tr/\min(l,r)\le2\sqrt t$.
Divide by the same $2l$
and integrate over these
inputs, then add the small
distance portion.
This proves~\eqref{eq:E2}
with the claimed dependence
and arbitrary centers $b$.
The diameter of the
support of $\nu$ is bounded
in terms of the support
and target set diameters
and their separation; for
the compact curve family
these are fixed constants.

Next let $\nu_1,\ldots,\nu_d$
be real-line probabilities
with the same~\eqref{eq:E2}
and bounded diameters.
Let $e_i$ denote the coordinate
unit vectors and consider
\[
 H(z_1,\ldots,z_d)=\sum_{i=1}^d
                        (e_i z_i+E_i(z_i)),
                 \qquad\operatorname{Lip}(E_i)\le1/(2\sqrt d).
\]
Then $H_*(\bigotimes_i\nu_i)$
obeys~\eqref{eq:ANC} with
common modulus $C t^\alpha$
and a fixed enlarged radius
factor depending only on
dimension. Indeed for each
unit normal $\xi$ choose
$i$ with $|\xi_i|\ge1/\sqrt d$,
and hold all other inputs
fixed. The scalar output
normal coordinate as a
function of $z_i$ has for
two points a difference
in modulus at least
$|z_i-z'_i|/(2\sqrt d)$,
by the reverse triangle
inequality and the perturbation
bound. Its sign of difference
is that of the linear
part as well. Hence all
effective slice points in
the target ball $B(y,r)$
and width-$tr$ slab are
within an interval of
radius $5\sqrt d\,tr$
around any one such point.
Apply~\eqref{eq:E2} centered
at that point with scale $r$;
when $5\sqrt d\,t\ge1$, the original effective slice already lies in the radius-$25r$ comparison interval: the scalar normal estimate is not needed, since any two effective points have full output separation at most $2r$ and the slice map has lower Lipschitz bound $1-1/(2\sqrt d)\ge1/2$. Their input distance is at most $4r$; multiplying its mass bound by $(5\sqrt d\,t)^\alpha\ge1$ gives the same estimate.
The enlarged radius-$25r$
input interval has all
outputs in a fixed multiple
of the target ball, since
the full slice map has
Lipschitz constant at most
two and its center is
effective. Integrate over
the other input variables.
This proves affine
non-concentration of the
whole image, without a
density assumption; its
support diameter is uniformly
bounded by the sum of
the coordinate input
diameters times the common
Lipschitz bound.

An example demonstrates
the role of the random
extension. Let
$A=[0,1]\times\{0\}$,
$\pi$ the first coordinate,
and take normalized length
on the vertical segment
$\{0\}\times[0,1]$.
The direct projection is
a point mass. The extended
output has the law of
$YU$ where $Y$ is now the
uniform vertical coordinate;
it is atomless by the
continuous conditional
law for $Y>0$ and obeys
\eqref{eq:E2}. If we put
half the mass on each
of the horizontal and
vertical segments, the
original measure is
Ahlfors 1-regular:
every sufficiently small
ball centered on a
segment contains length
comparable to its radius
and the total length in
it is at most a fixed
multiple of that radius.
This implies uniform
perfectness by enlarging
the radius by a sufficiently
large fixed factor (larger
radii before containing
the support are handled
by the same length bounds).
The direct horizontal
projection still has
an atom of mass one half,
while the extended
probability preserves the
entire horizontal contribution
and satisfies~\eqref{eq:E2}.

\section{Transverse groups on finite-type curves}
\subsection{Local chart coordinates at stationary points}
Assume~\eqref{eq:finite}.
At any $t_0$ let $l$ be the
first order of a nonzero derivative
of $\gamma$. Then $l\le k-d+1\le k-1$:
the list of $k-l+1$ remaining
vectors must span $d$ dimensions.
Choose as $\pi$ projection in
the direction of $\gamma^{(l)}(t_0)$
with unit normalization.
Locally Taylor's theorem
with integral remainder writes
\[
                   \gamma'(t)=(t-t_0)^{l-1}V(t),
                   \quad V\in C^1,\quad\pi V(t)\ge c>0 .
\]
For $l=1$ simply take $V=\gamma'$.
For $l>1$, Taylor's formula for $\gamma'$ gives explicitly
\[
 V(t)=\frac{1}{(l-2)!}\int_0^1(1-q)^{l-2}
        \gamma^{(l)}(t_0+q(t-t_0))\,dq .
\]
Indeed all lower-order terms vanish, and $V(t_0)=\gamma^{(l)}(t_0)/(l-1)!$.
It is $C^1$ since $l+1\le k$,
and at $t_0$ points in the
chosen direction. Shrink the
neighborhood so that
$|V|/(\pi V)\le2$ throughout.
On either side of $t_0$,
the projected coordinate
$s=\pi\gamma(t)$ is strictly
monotone and
$|s-s'|\ge c' |t-t'|^l$:
integrate the projected
derivative in modulus,
which is at least
$c|t-t_0|^{l-1}$ there,
and this integral over
any interval on that
side is minimized at the
endpoint $t_0$ for a given
length. Consequently on
each closed half-chart
the graph function
$G(s)=\gamma(t(s))$ satisfies
\begin{equation}\label{eq:chart}
 \pi G(s)=s,\qquad |G'|\le2,\qquad
 |G'(s)-G'(s')|\le C|s-s'|^\zeta,
                             \quad\zeta=1/(k-1).
\end{equation}
In fact $G'=V(t)/\pi V(t)$
away from the endpoint,
whose extension is
continuous across the endpoint
as a one-sided derivative
(integrate the bounded
continuously extending
derivative in the $s$
coordinate to identify that value).
The inverse $t(s)$ is
$1/l$-Hölder by the
preceding lower bound and
$V/\pi V$ is Lipschitz,
so $G'$ is $1/l$-Hölder
and hence $\zeta$-Hölder
on the fixed compact
coordinate interval.
For a regular point $l=1$
the chart covers a full
neighborhood. For a stationary
point use both half-charts.
A finite subcover by such
neighborhoods on the compact
parameter intervals produces
finitely many closed arcs
covering the curve family.
Each arc is bi-Lipschitz
to its projected coordinate
by~\eqref{eq:chart}, even
when it originated at a
stationary point.

Assign any multiply covered
point of the image to the
first arc containing it
in a fixed enumeration.
This yields a disjoint
Borel decomposition of
$\sigma$ into restrictions
$\lambda$ of mass at most one
supported on the closed
arcs. We will treat each
restriction with constants
allowed to depend on its
arc but exponents common
to all. Fix one such arc
$A=G(J)$ and set
$\mu=\pi_*\lambda$.
Then $\lambda=G_*\mu$ by
the inverse projection,
and Section 3 gives
$\mu\le\nu$ for a complete
probability $\nu$ satisfying
\eqref{eq:E2}, based on the
whole original $\sigma$.

\subsection{Uniform small-tangent bounds}
For every unit direction $\theta$,
we claim
\begin{equation}\label{eq:tangent}
 \mu\{s:|\theta\cdot G'(s)|\le v\}
                       \le C_\gamma v^{\delta/(k-1)}
                                             \quad(0<v<1).
\end{equation}
Indeed away from the endpoint
of a stationary chart,
$\gamma'(t)=(\pi\gamma'(t))G'(s)$;
the factor is bounded so
the small-tangent condition
implies $|\theta\cdot\gamma'(t)|
\le C v$. The endpoint itself
does not contribute any mass
by the ball bound
\eqref{eq:power}.
On the compact product of
the original parameter
interval and the unit sphere,
condition~\eqref{eq:finite}
ensures a nonzero derivative
of $h(t)=\theta\cdot\gamma'(t)$
of some order $j$ between
zero and $k-1$. By continuity
and compactness choose
finitely many rectangles
consisting of parameter
intervals and direction
neighborhoods covering
this product, each with a
uniform lower bound $c>0$
for one fixed derivative
order. The minimum lower
bound over this finite
cover remains positive.
On a rectangle with $j=0$,
for sufficiently small $v$
there are no small values.
For $j\ge1$ the small-value
set of $|h|\le Cv$ in
that parameter interval
is coverable by at most
$j$ intervals of length
$O(v^{1/j})$. Here is the
argument: otherwise one
can choose $j+1$ pairwise
$C'v^{1/j}$-separated points
where the values all have
modulus at most $Cv$
(for example use a maximal
separated set; if its
size is at most $j$,
its radius neighborhoods
already cover).
If the chosen points are $t_0<\cdots<t_j$, their divided difference satisfies
\[
 \left|\sum_{q=0}^j\frac{h(t_q)}{\prod_{a\ne q}(t_q-t_a)}\right|
 \le\frac{(j+1)Cv}{(C'v^{1/j})^j} =\frac{(j+1)C}{(C')^j}.
\]
The divided-difference
mean value theorem gives
a derivative of order $j$
at an interior parameter
point divided by $j!$,
contradicting the lower
bound $c/j!$ when $C'$
satisfies $(C')^j>(j+1)j!C/c$. In the mean value step one subtracts the degree-$j$ interpolating polynomial and applies Rolle's theorem $j$ times between the $j+1$ zeros.
Thus the asserted cover
holds. The image diameter
of each such interval is
$O(v^{1/j})$ by the
bounded derivative of
$\gamma$. Use the original
ball mass upper bound
from~\eqref{eq:power} to
bound its $\lambda$ mass by
$C v^{\delta/j}$.
For $v<1$ and $j\le k-1$
this is at most
$C v^{\delta/(k-1)}$.
Sum over the finite
cover (for each fixed
$\theta$ only take the
appropriate direction
rectangles), adjusting
the multiplier for larger
$v$. This proves
\eqref{eq:tangent}.
The key point is that
we use the mass estimate
of the original $\sigma$
on the chart images,
not uniform perfectness
of its restriction.

\subsection{Forming and normalizing a good group}
Take $d$ independent samples
in $J$, with their
subprobability product
measure $\mu^{\otimes d}$,
and write
$A(\mathbf s)=[G'(s_1)\cdots\ G'(s_d)]$.
For each new vector after
the previous ones, select
a unit normal to their span
whenever they have remained
independent (for the
first vector select any
unit direction). In the image chart the first vector cannot be bad, since $\pi G'=1$ implies $|G'|\ge1$. For the parameter version below this first step is estimated by the same small-tangent bound as the other steps.
If its orthogonal distance
to the preceding span
is smaller than $u^{1/d}$,
the projection onto this
normal has modulus smaller
than $u^{1/d}$. Conditional
on previous parameters,
\eqref{eq:tangent} bounds
the measure of this bad
choice by
$C u^{\delta/[d(k-1)]}$.
One can make the choice
measurable by projecting
standard coordinate vectors
and choosing the first
nonzero such projection,
normalized. If no step
is bad, the determinant
magnitude is at least
$u$ by Gram--Schmidt.
For each index $j$, integrate the indicator of the first failure at step $j$ first in $s_j$ with respect to $\mu$. The conditional slice bound is uniform in every preceding successful tuple, and the other factors have mass at most one. Thus every first-failure integral is at most $C u^{\delta/[d(k-1)]}$; the sum over $d$ indices is at most $d C u^{\delta/[d(k-1)]}$. This gives
\begin{equation}\label{eq:transverse}
 \mu^{\otimes d}\{|\det A(\mathbf s)|<u\}
                        \le C u^{a},\qquad
                              a=\frac{\delta}{d(k-1)} .
\end{equation}
The input masses are at
most one, so the same bound
for a conditional factor
bounds the iterated subprobability
integral. Pushing the
bad-group measure by the
map $\sum_iG(s_i)$ gives
an exceptional positive
measure of this mass in the
convolution $\lambda^{*d}$.

Now partition the compact
parameter interval $J$
into intervals of length
at most $c u^{1/\zeta}$,
with number $O(u^{-1/\zeta})$,
where $c>0$ will be chosen
using the chart constant.
For each product box
intersecting the good
support choose a representative
$\mathbf s^0$ with
$|\det A(\mathbf s^0)|\ge u$.
Here $A=A(\mathbf s^0)$
has bounded norm
$\|A\|\le2\sqrt d$ by
\eqref{eq:chart}; hence
$\|A^{-1}\|\le C_d/u$ from
the singular-value product.
On the closed interval of
the $i$th box put
\[
 E_i(s)=A^{-1}(G(s)-G(s_i^0))
                                      -e_i(s-s_i^0).
\]
Its derivative has norm
$\|A^{-1}(G'(s)-G'(s_i^0))\|
\le C u^{-1}|s-s_i^0|^\zeta
\le C c^\zeta$ by
\eqref{eq:chart}. Choose
$c$ small so this is at
most $1/(2\sqrt d)$.
Extend $E_i$ to the real
line by keeping it constant
outside either endpoint,
with the same Lipschitz bound.
Define
\[
 H(\mathbf s)=\sum_i(e_i s_i+E_i(s_i)),
 \quad v=\sum_i G(s_i^0)-A\mathbf s^0,
                         \qquad\omega=H_*(\nu^{\otimes d}).
\]
Inside the box we have
$\sum_iG(s_i)=v+AH(\mathbf s)$
by definition. Since
$\mu\le\nu$, the good
restricted product measure's
image is dominated by
the full probability
$(v+A\,\cdot)_*\omega$.
No restriction is normalized
by its potentially small mass.
By the second part of
Section 3, $\omega$ satisfies
\eqref{eq:ANC} with common
modulus and radius factor,
independent of $u$ and
the selected box, even
though the inverse matrix
has norm $O(u^{-1})$.
Its support diameter is
uniformly bounded. Thus
the ambient theorem gives
\eqref{eq:uniform} uniformly
for these full probabilities.

There are at most
$O(u^{-d/\zeta})$ product
boxes and their domination
coefficients are all one.
Together with~\eqref{eq:transverse},
this verifies~\eqref{eq:groupinput}
for the fixed submeasure
$\lambda$ with
\[
         b=d,\quad B=d(k-1),\quad D=1,\quad
                         a=\delta/[d(k-1)] .
\]
Proposition~\ref{prop:grouping} now proves the
desired estimate for each
arc restriction. Its
exponent depends only on
$d,k,D_0,\beta,\epsilon$:
the exponent $a$, number
$B$, matrix loss $D$ and
the modulus of the
full extended probability
have precisely that
dependence, while chart
derivative bounds and
cutoffs only influence
multiplicative constants.
The finite number of
arcs can be added by
Minkowski in $L^p(B_R)$,
with the same $p$ chosen
uniformly. This proves
the image version of
Theorem~\ref{thm:main}.

\subsection{Parameter measures without image regularity}
Suppose instead the parameter
probability $\mu$ on the
compact interval itself is
uniformly perfect. We do
not need its pushforward
to be uniformly perfect.
Use the same reverse doubling
iteration~\eqref{eq:power}
in the parameter space.
In the divided-difference
argument for~\eqref{eq:tangent},
directly use $G=\gamma$,
$s=t$ and the parameter
Frostman estimate on the
hypothetical small intervals,
to get~\eqref{eq:tangent}
for $\gamma'(t)$ with
the same exponent.
For the full line input
$\nu=\mu$ condition
\eqref{eq:E2} (with a
fixed enlarged ball and
possibly better exponent)
already follows from
\eqref{eq:power}: if the
test interval around an
arbitrary center has
nonzero mass, recenter
at one of its support
points, enlarge the small
radius by two, and compare
with a fixed multiple
of the larger radius
around the original center.
When the scale ratio is bounded below, monotonicity in the radius suffices after increasing the constant.
No positive arc extension
is needed in this parameter
case. The independent-group
argument proceeds exactly
as before using~\eqref{eq:transverse}.
The derivative $\gamma'$
is Lipschitz since $k\ge2$,
so the box side length
may now be $c u$, giving
$B=d$ instead of $d(k-1)$;
the matrix norm is bounded
by $\sqrt d\|\gamma'\|_\infty$
and the determinant is
still at least $u$.
The same normalization
and grouping proof yields
the parameter-pushforward
assertion, without requiring
the image measure to pass
the reverse doubling test.
For instance
$\gamma(t)=(t^2,t^3,\ldots,t^{d+1})$
is stationary at zero
but the derivatives of
orders $2,\ldots,d+1$
form a triangular matrix
with nonzero diagonal
at every $t$, so the
finite-type spanning holds
with $k=d+1$.

\section{Smooth curves: necessity and consequences}
\subsection{A general thin-slab necessary bound}
Suppose $\sigma$ is a compactly
supported probability with
$\int_{B_R}|\widehat\sigma|^p
\le C R^\epsilon$ for one
finite $p\ge1$ and $0<\epsilon<1$.
Then for any positive integer
$m$ with $2m\ge p$,
\begin{equation}\label{eq:necessary}
          \sigma(W(r))\le C' r^{(1-\epsilon)/(2m)}
                  \quad (0<r\le1)
\end{equation}
uniformly over affine
hyperplanes $W$.
Indeed rotate coordinates
so the unit slab normal is
the first coordinate, and
choose a one-dimensional
nonnegative smooth compact
weight $\phi$ with
$\check\phi\ge0$ and bounded
below by a positive number
near zero, as constructed
in Section 2. Use the
frequency weight
$\phi(r\xi_1/c)\prod_{j=2}^d\phi(\xi_j/c)$
for fixed $c>0$ small,
depending on $m$ and the
support diameter. It is
bounded and supported in
$B_{C/r}$. Expand the
weighted $2m$ moment as
the double integral of
the inverse kernel on
the difference of two
independent $m$-fold sums.
That kernel is nonnegative,
with factor $c^d/r$ and
argument scalings $c/r$
in the normal and $c$
tangentially.
When all $2m$ input
points belong to $W(r)$,
the normal of the sum
difference is bounded
by $2mr$ (the affine
center cancels), and
the tangential part by
$m$ times the fixed
support diameter. Taking
$c$ sufficiently small
keeps the scaled coordinates
in the neighborhood of
strict inverse-kernel
positivity. Those pairs
therefore contribute
at least $c' r^{-1}
\sigma(W(r))^{2m}$.
The whole weighted
integral is bounded
by $C r^{-\epsilon}$
from the assumed moment
and $|\widehat\sigma|\le1$,
since $2m\ge p$.
Rearranging proves
\eqref{eq:necessary}.

\subsection{A universal image-measure characterization}
\begin{theorem}\label{thm:converse}
Let $\gamma$ be a smooth
curve on a compact interval
with some positive-order
derivative nonzero at
every parameter point
(the first such order may vary).
Then every uniformly perfect
probability on its image is
Fourier flattening if and
only if all positive-order
derivatives span $\R^d$ at
each point. Equivalently
there is one finite $k$
with property~\eqref{eq:finite}.
If spanning fails, a positive
Ahlfors 1-regular probability
on a one-sided short arc
fails flattening for any
fixed loss $0<\epsilon<1$
and all finite $p$.
\end{theorem}
For sufficiency, at each
point some finite list of
derivatives already spans,
and spanning persists in
a neighborhood by continuity
of an appropriate determinant.
A finite subcover yields
one uniform finite $k$,
so Theorem~\ref{thm:main}
applies.
For necessity choose a
point $t_0$ of failure and
unit normal $\theta$
orthogonal to every
positive-order derivative
there. Let $l$ be the
finite first nonzero
motion order at that point,
which exists by assumption.
Take one available short
side and use the scalar
projection along that
derivative exactly as
in Section 4 to obtain
an injective Lipschitz
graph $G(s)$, where now
$s\in[0,b]$ is projection
length measured from
the starting point after
reversing orientation
if necessary. We have
$s\asymp |t-t_0|^l$ by
Taylor with lower and
upper derivative bounds
in the initial small
neighborhood, and the
map $G$ is bi-Lipschitz
since the projected
coordinate is its
parameter and its
derivative is bounded.
The normal scalar
function of the original
curve has every
positive-order derivative
zero at $t_0$. For each
integer $M$ apply Taylor
through order $lM-1$
(with remainder bounded
by the $lM$th derivative
since the curve is smooth),
to conclude
$|\theta\cdot(G(s)-G(0))|
\le C_M s^M$.
Fix the probability $\sigma=G_*(b^{-1}\mathrm{Leb}|_{[0,b]})$ once and for all, independently of $p,\epsilon,M$. Its bi-Lipschitz
property gives Ahlfors
1-regularity and hence
uniform perfectness by
the same ball estimates
as in Section 3.
The hyperplane through
$G(0)$ normal to $\theta$
has width-$r$ neighborhood
containing the image of $[0,(r/C_M)^{1/M}]$ whenever $r\le C_M b^M$, where we can choose $C_M>0$. Its $\sigma$-mass is at least $b^{-1}C_M^{-1/M}r^{1/M}$. All these estimates hold for the same arc and fixed measure because the curve is smooth.
For any assumed finite
moment and $0<\epsilon<1$,
choose integer $m$ as in
\eqref{eq:necessary}
and $M>2m/(1-\epsilon)$.
Then $1/M<(1-\epsilon)/(2m)$, and dividing the lower estimate by the upper power from~\eqref{eq:necessary} produces the factor $r^{1/M-(1-\epsilon)/(2m)}\to+\infty$ as $r\downarrow0$, a contradiction.
This proves necessity,
including the stronger
failure for every stated
loss. It is a statement
about universal image
probabilities, not about
each possible measure
avoiding the bad point.
If the hypothesis of
a finite first moving
order at every point
is deleted, a pure
parameter pathology
can invalidate the
derivative criterion:
a smooth strictly
monotone change of
parameter on a side
that is infinitely
flat at its starting
point (for example
an appropriate
normalization of
$e^{-1/t}$ at $t>0$
with value zero at
zero) makes every
motion derivative
vanish there while
leaving the geometric
arc unchanged. Thus
that hypothesis
distinguishes genuine
infinite-order normal
contact from a
stationary reparameterization.

\subsection{Consequences for Fourier level sets and convolutions}
For any probability
satisfying the conclusion
of Theorem~\ref{thm:main},
three standard consequences
follow with quantitative
exponents from the
local estimates. First for
each $\eta>0$ there
exists $\tau>0$
so that
\[
        |\{\xi\in B_R:|\widehat\sigma(\xi)|>R^{-\tau}\}|
                                          \lesssim_\eta R^\eta .
\]
Take the $p$th moment
at loss $\eta/2$ and
choose $\tau=\eta/(2p)$;
Chebyshev gives
$R^{\tau p}\int_{B_R}
|\widehat\sigma|^p\lesssim R^\eta$.

Second for every $\eta>0$
there exists an integer $m$
so that
$\sigma^{*m}(B(x,r))
\lesssim_\eta r^{d-\eta}$
for $0<r\le1$, all centers $x$.
Choose $m\ge p$ for
the moment with loss $\eta$.
Take a nonnegative smooth
physical-space function
majorizing $1_{B_1}$,
with compactly supported
Fourier transform; for
example use the inverse
of a compact smooth
frequency autocorrelation
as in Section 2, rescaled
so it is bounded
below on $B_1$ and
multiply by a fixed
constant. Integrate
the translated and
rescaled function
against $\sigma^{*m}$.
Fourier inversion gives
the upper bound by
$C r^d\int_{B_{C/r}}
|\widehat\sigma|^m\lesssim
r^{d-\eta}$, using
absolute values of the
transform and
$|\widehat\sigma|\le1$.
This proves the ball
mass assertion.

Third suppose $f\in L^1\cap L^2$,
$\operatorname{supp}\widehat f
\subset B_R$ and
$\|f\|_2\ge R^\eta\|f\|_1$.
Choose a moment exponent
$p>2$ at loss $\eta$,
increasing it if needed.
Plancherel and Hölder
give
\[
 \|f*\sigma\|_2
   \le \|\widehat\sigma\|_{L^p(B_R)}
                      \|\widehat f\|_{2p/(p-2)}
   \le C R^{\eta/p}\|f\|_1^{2/p}\|f\|_2^{1-2/p}
   \le C R^{-\eta/p}\|f\|_2 .
\]
In the middle inequality
interpolate the $L^2$ norm
of $\widehat f$ with its
supremum bound $\|f\|_1$.
Thus we obtain the spectral
flattening inequality
for high-$L^2$ band-limited
inputs. These conclusions
are local in frequency
or refer to convolution
ball masses; none requires
or asserts global
integrability of a fixed
Fourier power or pointwise
Fourier decay.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning,
literature examination, editing and LaTeX typesetting.
The authors take full responsibility for the content of this paper.

\par\noindent\textit{Lean 4 formalization.} The numbered results are formalized in Lean 4; the source and verification information are available at \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/183616e3b3e99b2a387857e062a60685afd4c9b9/fourier-flattening-of-uniformly-perfect-measures-on-finite-type-curves}{the fixed paper-specific repository commit.}


\begin{thebibliography}{99}
\bibitem{AK}
A. Algom and O. Khalil,
$L^2$-Flattening of self-similar measures on non-degenerate curves,
\href{https://arxiv.org/abs/2507.07321}{arXiv:2507.07321} (2025).

\bibitem{AO}
A. Algom and T. Orponen,
Uniformly perfect measures on strictly convex planar graphs
are $L^2$-flattening,
\href{https://arxiv.org/abs/2509.09354v2}{arXiv:2509.09354v2} (2025).

\bibitem{K}
O. Khalil, Exponential mixing via additive combinatorics,
\href{https://arxiv.org/abs/2305.00527v3}{arXiv:2305.00527v3} (2023).
\end{thebibliography}
\end{document}